\documentclass[11pt,a4paper]{article}
\usepackage[left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\DeclareFontFamily{T1}{mssctt}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{mssctt}{m}{n}{<->s*[0.97]ec-lmtt10}{}
\DeclareFontShape{T1}{mssctt}{m}{it}{<->s*[0.97]ec-lmtti10}{}

\usepackage{amsmath,amssymb,amsthm,xcolor,booktabs,fancyhdr,hyperref}
\definecolor{ink}{HTML}{152C44}
\definecolor{teal}{HTML}{006F67}
\definecolor{muted}{HTML}{455C70}
\hypersetup{colorlinks=true,urlcolor=teal,citecolor=teal,linkcolor=teal,
pdftitle={Shared inputs across splits in min-sum subset convolution},
pdfauthor={Nikita Miropolskiy}}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{claim}[lemma]{Claim}
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\Rk}{\operatorname{R}_{\mathbb Z}}
\newcommand{\arank}{\widetilde{\operatorname{R}}_{\mathbb Z}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cE}{\mathcal E}
\newcommand{\vP}{\mathbf p}
\newcommand{\vX}{\mathbf x}
\newcommand{\vY}{\mathbf y}
\newcommand{\vG}{\mathbf g}
\newcommand{\vZ}{\mathbf z}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\sffamily\bfseries\color{teal}\small RESEARCH DRAFT \quad / \quad 28 DECEMBER 2026\par}
\vspace{12pt}
{\LARGE\bfseries\color{ink}Shared inputs across splits in\\[4pt]min-sum subset convolution\par}
\vspace{12pt}
{\large Nikita Miropolskiy\par}
{\small\href{https://orcid.org/0009-0002-7493-5514}{ORCID 0009-0002-7493-5514}}
\end{center}
\begin{abstract}
We study exact min-sum subset convolution for integer tables given in binary.
Several ways to split a local block into a prefix and a suffix can use
the same two input axes of a single tensor. Only the output axis records
the split. Combining this construction with an integer asymptotic rank
bound gives a proposed deterministic time bound of $O^*(2.79823^n)$
and space bound of $O^*(2.588^n)$. We describe an algorithm for generating
integer factors at every power by solving linear systems on histogram
classes. Its efficiency proof gives no usable threshold for the power.
Lean verifies a deterministic filter on explicit lists, its termination,
exact tensor contractions conditional on decompositions and the
RAM program for writing all outputs. The fast computation of the
input to this program remains to be formalized.
\end{abstract}

\section{Problem and scope}
Two tables assign integers of magnitude below $2^\beta$ to subsets
of $[n]$. The output for each subset is the least sum obtained by
partitioning it between the tables. Direct enumeration visits $3^n$
ordered disjoint pairs. Throughout, $O^*$ hides a polynomial in
$n+\beta+2$. This distinction matters for binary weights. The
$O^*(2^n M)$ algorithm of Björklund et al.~\cite{bhkk} for magnitudes
at most $M$ is particularly effective when $\beta$ is small.

\begin{claim}[Proposed asymptotic bound]\label{cl:goal}
One fixed deterministic random-access program computes every output
in time $O^*((279823/100000)^n)$ and peak space
$O^*((2588/1000)^n)$ for all $n,\beta\ge0$.
\end{claim}

We charge squared running maximum bit width per integer operation,
including indirect memory access. Space is the product of the highest
address used plus one and this width. All working integers and addresses
will have polynomial bit length. The abstract machine in
Section~\ref{sec:verification} makes the quantifiers precise.

The row-sharing construction~\cite{row} gives bases $2.80873497$
and $2.57998897$ for the two resources. We use its strategy of
computing filtered products on shared rows and correcting the extra
terms. Our time estimate improves that comparison at the expense
of space. The proposed change is to share whole local subsets
across many splits, with the mask address on just one input.
The quantitative step relies on Yan and Gan~\cite{yg}. We give
both a uniform factor generator and the precise point where its
asymptotic guarantee enters. A finite-size speedup remains open.

\section{Reduction to exact filtered products}
\label{sec:filtered-reduction}

Let $\Omega=[n]$ and let $f,g$ be integer tables on the subsets of
$\Omega$, with absolute values below $2^\beta$. We want every value
\[
 h(S)=\min_{A\sqcup B=S}\bigl(f(A)+g(B)\bigr).
\]
Here $\sqcup$ requires disjointness. Throughout this section all
logarithms are binary, $\oplus$ denotes symmetric difference on sets
and addition on binary vectors, and $[P]$ denotes the indicator of $P$.

\subsection{One refinement step}

Add $2^\beta$ to each input entry and write the shifted values in
$\beta+1$ bits, padding with leading zeros. At the start of a step
let $F,G$ be the prefixes already read and let $H$ be their exact
min-sum subset convolution. These three tables start at zero. Write
$\epsilon_A,\eta_B$ for the next bits of the two inputs.

\begin{lemma}[Bit refinement]
The new output table is
\[
 H'(S)=2H(S)+
 \min_{\substack{A\sqcup B=S\\ F(A)+G(B)=H(S)}}
       (\epsilon_A+\eta_B).
\]
\end{lemma}
\begin{proof}
Each pair attaining the old minimum costs at most $2H(S)+2$ after
the update. Every other pair now costs at least $2(H(S)+1)$.
Ties at this boundary leave the displayed minimum unchanged.
\end{proof}

All pairs are eligible again when the next step starts. After the last
step subtract $2^{\beta+1}$ from each output.

A triple of colour classes is an ordered partition of $\Omega$ into
$A,B,\Omega\setminus S$. For the three roles use the signed
values and bit labels below, expressed as functions
of each role's own class $C$.
\[
\begin{array}{c|ccc}
\text{role}&1&2&3\\ \hline
 \omega_i(C)&F(C)&G(C)&-H(\Omega\setminus C)\\
 b_i(C)&\epsilon_C&\eta_C&0 .
\end{array}
\]
Handle each triple of class sizes separately. Choose a permutation
$\sigma$ of the roles so that the reordered class sizes divided by $n$
satisfy $p_1\le p_3\le p_2$ (the empty universe is immediate).
Write the reordered classes as $L,R,\Omega\setminus T$, with
$T=L\sqcup R$, and define
\[
 X(L)=\omega_{\sigma(1)}(L),\qquad Y(R)=\omega_{\sigma(2)}(R),\qquad
 Z(T)=-\omega_{\sigma(3)}(\Omega\setminus T).
\]
The residual $X(L)+Y(R)-Z(T)$ equals the old cost minus $H(S)$
and is nonnegative. The original output index $S$ is the complement
of the class assigned to role 3. We keep the permutation, including
its action on the bit labels, fixed throughout each computation for
this size profile.

\subsection{Cells and addresses}

A task partitions $\Omega$ into an outer prefix
$P_0$, an ordinary suffix $Q_0$, and $b$ labelled blocks
$\mathcal B_1,\ldots,\mathcal B_b$. A split $\pi$ selects in each
block a prefix $P_\ell$ and its complementary suffix $Q_\ell$.
Write $P=\bigsqcup_{\ell=0}^bP_\ell$ and
$Q=\bigsqcup_{\ell=0}^bQ_\ell$. The three prescribed prefix counts
on $P_\ell$ are $(a_\ell,b_\ell,c_\ell)$ and the suffix counts on
$Q_\ell$ are $(u_\ell,v_\ell,w_\ell)$. All these are integers.
For $\ell\ge1$ the counts are the same across blocks and
$w_\ell=0$. We allow $b=0$. The total counts must agree with the
size profile. For correctness the tasks and their splits need only
cover every colouring of that profile at least once.

A cell $c=(\pi,I,J,s)$ specifies disjoint first and second prefix sets
$I,J$ of the prescribed sizes on each piece, and a suffix union
$s\subseteq Q$ with $|s\cap Q_\ell|=u_\ell+v_\ell$.
In particular $Q_\ell\subseteq s$ for $\ell\ge1$.
Write $I_\ell=I\cap P_\ell$, $J_\ell=J\cap P_\ell$ and
$s_0=s\cap Q_0$. The candidate cuts $U\sqcup V=s$ obey
$|U\cap Q_\ell|=u_\ell$ and $|V\cap Q_\ell|=v_\ell$.
Each cell has exactly
\[
 \mathcal K=\prod_{\ell=0}^b\binom{u_\ell+v_\ell}{u_\ell}
\]
such cuts. Its genuine candidates have $L=I\cup U$, $R=J\cup V$,
and the common third argument $T_c=I\cup J\cup s$.
Different split occurrences remain different cells, even if some
of their candidates coincide.

For one evaluation use binary addresses $\alpha\in\mathbb F_2^\tau$.
A fixed linear map sends $\alpha$ to $(D^0_\alpha,\mu_\alpha)$,
where $D^0_\alpha\subseteq P_0$ and
$\mu_\alpha=(\mu_{\alpha,1},\ldots,\mu_{\alpha,b})$ consists of
local binary addresses. A fixed linear map in local coordinates sends
$\mu_{\alpha,\ell}$ to a subset of $P_\ell$, using the relative
numbering of that prefix for split $\pi$. Let $D^1_{\mu_\alpha}$
be the union of these local masks, and put
\[
 D_\alpha=D^0_\alpha\cup D^1_{\mu_\alpha},\qquad
 E_\alpha=I\oplus(D_\alpha\setminus J).
\]
Dependence on $\pi$ is implicit. An address is valid at $c$ when
$|E_\alpha\cap P_\ell|=a_\ell$ for every $\ell$. A valid address
is stationary if $E_\alpha=I$ and moving otherwise. Its first input
is $L_\alpha=E_\alpha\cup U$. The other two arguments $R,T_c$
are unchanged. In particular a moving term need not have
$T_c=L_\alpha\cup R$.

\subsection{The dense sum and its readout}

For any two functions $f_1,f_2$ with values in a commutative ring
we need the cell values
\begin{equation}
 \mathcal D(c)=
 \sum_{\alpha\ \mathrm{valid\ at}\ c}
 \ \sum_{U\sqcup V=s} f_1(E_\alpha\cup U)f_2(J\cup V),
 \label{eq:general-cell-sum}
\end{equation}
where cut sizes are always prescribed. The ring will encode filter
residues. We describe the linear input and output maps explicitly.

Fix $J_0$. On the subsets of $P_0\setminus J_0$ consider the
translation action of the image of
$\alpha\mapsto D^0_\alpha\setminus J_0$. Choose one representative
$B_i$ from each coset by binary elimination. Rows $i$ may be processed
in batches. For a set $A'$ in the union of the labelled blocks,
of size $a_\ell+u_\ell$ in each block, and $U_0\subseteq Q_0$ of
size $u_0$, form
\[
 F_i(\mu,A',U_0)=
 \sum_{\alpha:\,\mu_\alpha=\mu}
 [\,|B_i\oplus(D^0_\alpha\setminus J_0)|=a_0\,]\,
 f_1\bigl((B_i\oplus(D^0_\alpha\setminus J_0))\cup A'\cup U_0\bigr).
\]
An invalid summand is skipped. For $B'$ of sizes $b_\ell+v_\ell$
and $V_0\subseteq Q_0$ of size $v_0$, put
$G(B',V_0)=f_2(J_0\cup B'\cup V_0)$. Extend both tables by zero
at other ordinary suffix sizes. First add the sparse input
contributions to the indicated entries. Then apply the subset zeta
transform to the last argument of each table, replacing a value at
$W\subseteq Q_0$ by the sum over its subsets.

At each $W$ use the tensor with input axes $(i,\mu,A')$ and $B'$
and output axis $(i',\pi,I'_+,J_+)$, where $J_+=J\setminus J_0$
and $I'_+$ is any subset of the local prefixes outside $J_+$.
The coefficient is zero unless $i=i'$. For equal rows it is one
exactly when, in every block $\ell\ge1$,
\begin{align*}
 B'\cap P_\ell&=J_\ell,\\
 A'\cap P_\ell&=(I'_+\cap P_\ell)
       \oplus\bigl((D^1_\mu\cap P_\ell)\setminus J_\ell\bigr),
 & |A'\cap P_\ell|&=a_\ell,\\
 (A'\cap Q_\ell)\sqcup(B'\cap Q_\ell)&=Q_\ell .
\end{align*}
All other coefficients are zero. The two input axes are independent
of $\pi$. For $b=0$ the local data are empty and this operation
just multiplies each row by the common second input.

\begin{lemma}[Reading a recipient]
Apply subset M\"obius inversion on the ordinary suffix to each
output of the tensor. For $c$ find the unique row $i$ and any
$\gamma$ with $I_0=B_i\oplus(D^0_\gamma\setminus J_0)$.
Read the inverted value at $s_0$ and at
\[
 (i,\pi,I'_+,J_+),\qquad
 I'_+=(I\setminus I_0)\oplus(D^1_{\mu_\gamma}\setminus J_+).
\]
This yields \eqref{eq:general-cell-sum}, including its address
multiplicities.
\end{lemma}
\begin{proof}
For a fixed pair of ordinary suffix sets the coefficient contributed
by inversion is zero unless their union is $s_0$, by the alternating
subset sum. Equality of the sum of their sizes with $|s_0|$ then
forces disjointness. The block conditions impose the local cuts. In
the summand of $F_i$ indexed by $\alpha$, the first outer prefix is
$I_0\oplus(D^0_{\alpha\oplus\gamma}\setminus J_0)$.
Linearity gives the corresponding local prefix
$(I\setminus I_0)\oplus(D^1_{\mu_{\alpha\oplus\gamma}}\setminus J_+)$.
All size tests are applied to the resulting donor. The substitution
$\alpha\mapsto\alpha\oplus\gamma$ is a bijection of the address space
for every permitted choice of $\gamma$.
\end{proof}

\subsection{Separating moving terms from genuine equalities}

Set $\iota(C)=\sum_{i\in C}2^{i-1}$ and $M=2^{\beta+5}$.
For filtering only, replace $X(C),Y(C),Z(C)$ by
$\widehat X(C),\widehat Y(C),\widehat Z(C)$, respectively, by
adding $M\iota(C)$ to each value on its actual argument $C$.
The third argument is $T_c$ even when the original output occurs on
an input axis. The tested residual is
\begin{align*}
 \rho&=\widehat X(L_\alpha)+\widehat Y(R)-\widehat Z(T_c)\\
 &=X(L_\alpha)+Y(R)-Z(T_c)+M\bigl(\iota(E_\alpha)-\iota(I)\bigr).
\end{align*}
Indeed $E_\alpha$ is disjoint from $J$ and the suffix contributions
cancel. The absolute value of the unmodified sum is below
$2^{\beta+3}$, since both input prefixes are below $2^{\beta+1}$
and $H$ is below $2^{\beta+2}$. Thus a moving term always has
nonzero $\rho$. At a stationary term $\rho$ is the original
nonnegative residual. In both cases $|\rho|<2^{B_*}$ for
$B_*=n+\beta+7$.

\begin{lemma}[One filter coordinate]
For $p\ge8$, choose uniformly one of $B_*p$ distinct primes $q\ge p$
and then choose $a$ uniformly in $\{0,\ldots,q-1\}$. Set
\[
 \chi(x)=\left\lfloor p\,\frac{ax\bmod q}{q}\right\rfloor .
\]
Keep a term when
$\chi(\widehat X)+\chi(\widehat Y)-\chi(\widehat Z)$
is $0$ or $-1$ modulo $p$. Every zero residual passes. The probability
of passing for a nonzero residual is at most $6/p$.
\end{lemma}
\begin{proof}
When $\rho=0$, the two fractional residues add to the third
modulo one. Rounding down creates a carry of zero or one.
More generally, passing implies that $a\rho/q$ is within $2/p$
of an integer, by writing the three scaled residues as integer parts
plus fractions in $[0,1)$. If $q$ does not divide $\rho$, the
residue $a\rho\bmod q$ is uniform. At most $4q/p+1$ residues
are in the indicated arc. The exceptional primes dividing $\rho$
number at most $B_*$. Adding their probability gives at most
$4/p+1/q+1/p\le6/p$.
\end{proof}

Only the averaging argument uses probability. For instance, one
can find enough primes by enumerating integers up to
$2m=64(B_*p)^2$ and testing divisibility. To see this, the central
binomial coefficient is at least $2^{2m}/(2m+1)$ and each prime
contributes a power at most $2m$ to it. The latter assertion follows
by subtracting the factorial valuations at each prime power, which
contributes at most one to the valuation. Hence the number of primes
through $2m$ is at least
$(2m-\log(2m+1))/\log(2m)$, enough even after discarding primes
below $p$. This elementary schedule costs a polynomial in $B_*p$,
which suffices for the growing number of coordinates below.

After choosing $j$ coordinates let
$\mathcal G_j=\prod_{\nu=1}^j\mathbb Z/p_\nu\mathbb Z$,
$\mathcal A_j=\{0,-1\}^j\subseteq\mathcal G_j$ and let $\chi$
denote the vector of chosen functions. Use the group algebra with
basis $e_h$, $h\in\mathcal G_j$, and $e_h e_k=e_{h+k}$.
In \eqref{eq:general-cell-sum} take the two inputs to be the
monomials $e_{\chi(\widehat X)}$ and $e_{\chi(\widehat Y)}$.
Sum the output coefficients at
$\chi(\widehat Z(T_c))+\mathcal A_j$ to count passing terms.
Weighting one input by its unmodified value computes the analogous
sum of $X$ or $Y$. The accepted offsets are distinct, so no term
is counted twice for different carries.

\subsection{Exact correction by matching lists}

Fix a split and an address. Write $D=D_\alpha$, and
$O=P\setminus(I\cup J)$. In the following list construction
all sizes are imposed separately on every prefix or suffix piece.
List on the left sets $E,O$ of the first and third prefix sizes
with
\[
 E\cap D=O\cap D,\qquad (E\cap O)\setminus D=\varnothing .
\]
For each such pair list all disjoint suffix choices $U,V$ of the
required sizes. Here $s=U\cup V$ is determined by these choices.
Use the structural key
\[
 (K_1,K_2,V)=
 \bigl(E\cap D,\ P\setminus(D\cup E\cup O),\ V\bigr).
\]
The required second-input residue ranges over
\[
 \chi\bigl(\widehat Z((P\setminus O)\cup s)\bigr)
 -\chi\bigl(\widehat X(E\cup U)\bigr)+\mathcal A_j.
\]
On the right list $J$ of the second prefix sizes with
$D\setminus J\ne\varnothing$, all right suffix sets $V$, and
each $K_1\subseteq D\setminus J$. The key is
$(K_1,J\setminus D,V)$ and the actual residue is
$\chi(\widehat Y(J\cup V))$.

\begin{lemma}[Correction identity]
Matches of structural keys and residues correspond bijectively to
passing moving occurrences for this address and split. After removing
them for all addresses, the remaining terms of cell $c$ consist of
exactly
\[
 \kappa(c)=\bigl|\ker(\alpha\mapsto D_\alpha\setminus J)\bigr|
\]
copies of each passing genuine candidate.
\end{lemma}
\begin{proof}
A match forces $J$ disjoint from $O$, both inside and outside $D$.
Put $I=P\setminus(J\cup O)$. Outside $D$ the key makes $E=I$
there. Inside $D$ the first set $E$ agrees with $O$, which is
the complement of $I$ within $D\setminus J$. This gives
$E=I\oplus(D\setminus J)$ and $E\ne I$. The prescribed sizes of
$O,J$ ensure the recipient sizes. The residue test is exactly the
filter test for this cell. Conversely, a moving occurrence determines
both records, including $K_1$, and exactly one accepted offset.
Stationarity is equivalent to $D_\alpha\setminus J=\varnothing$.
Every address in this kernel uses the same valid donor $I$ and the
same cut, independently of the filter. The kernel size is computable
by binary elimination.
\end{proof}

A dictionary for one structural key suffices. Within that key the
possible $J$ are obtained by completing $J\setminus D$ inside
$D\setminus K_1$. To stream the left side set the common part inside
$D$ to $K_1$ and partition the free positions outside $D\cup K_2$
between $E$ and $O$ with the required counts. Complete the left
suffix outside $V$. Empty size classes are skipped by testing their
counts before enumeration. Deterministic sorting of the right
residues and interval queries give polynomial overhead per record
and per reported match, apart from the $2^j$ possible offsets.
The right dictionary can be discarded after this key.

The total number of unfiltered moving occurrences for a map is also
available without a join. For a prefix piece of size $m$ with
counts $(a,b',c')$ and mask weight $d$, put
\[
 N_d(\ell)=
 \binom{d}{\ell,d-2\ell,\ell}
 \binom{m-d}{a-\ell,b'-d+2\ell,c'-\ell},
\]
where invalid multinomials vanish. A donor has the correct size
exactly when the numbers of positions of $I$ and $O$ inside the
mask agree, say at $\ell$. Thus for a fixed address take the product
over pieces of $\sum_\ell N_d(\ell)$ and subtract the product of
$N_d(0)$. This counts all valid moving prefix pairs. Multiply by the
number of allowed suffix unions and by $\mathcal K$, and sum over
addresses and split occurrences. The mask weights are taken in the
corresponding pieces. This calculation uses only polynomially many
arithmetic operations per address and split, with polynomial bit
lengths.

\subsection{Deterministic choice of the coordinates}

Within one task fix
\[
 J_*=\max\{1,\lceil\sqrt{\log\mathcal K}\rceil\},
 \qquad B_{\rm tot}=\lceil\log(2(J_*+1)\mathcal K)\rceil .
\]
Choose nonnegative integers $b_1,\ldots,b_{J_*}$ differing by at most
one, with sum $B_{\rm tot}$, and use $p_j=8\cdot 2^{b_j}$.
Write $d_j=\sum_{\nu\le j} b_\nu$ and
$e_j=\min(\lfloor\log\mathcal K\rfloor,d_j)$. Choose an integer
offset $s_*\ge0$ and prepare, before any trials, a map for each
stage with address length
\[
 \tau_j=\min\bigl\{|P_0\setminus J_0|,\ \max(0,e_j-s_*)\bigr\}.
\]
The size of $J_0$ is fixed. For a target address rate $t$ the
central choice is $s_*=\max(0,\lfloor\log\mathcal K\rfloor-
\lfloor nt\rfloor)$. The correctness proof allows arbitrary fixed
maps of these lengths. Different stages may have different kernels.

Start with all cells open. A round starts afresh with no filter
coordinates and the current set $\mathcal O$ of open cells.
When $\mathcal O$ is empty stop. Otherwise let
$U_*=\mathcal K|\mathcal O|$. For a partial filter let $F_*$ count
the passing genuine candidates of positive residual in $\mathcal O$,
once per cut in each cell. For map $i$ let $V_i$ be the number of
unfiltered moving occurrences and $M_i$ the number of passing moving
occurrences, both over \emph{all} cells, with address multiplicity.
At stage $j$ the objective after appending a trial coordinate is
\begin{equation}
 \Psi_j=\frac{F_*}{U_*}+
 \sum_{\substack{i\ge j\\ V_i>0}}\frac{M_i}{V_i},
 \qquad
 A_j=(J_*+1)2^{-d_j}.
 \label{eq:filter-potential}
\end{equation}

\begin{lemma}[Selecting one coordinate]
At every stage one can achieve $\Psi_j\le A_j$ by deterministic
trials. The procedure reports at most $\lfloor A_j V_j\rfloor+1$
moving matches per trial for the current map. It needs no list
matching for any later map in the same trial.
\end{lemma}
\begin{proof}
Before the first trial the sum of all normalized terms is at most
$J_*+1$. At later stages dropping the previous map can only decrease
the previous objective. Every occurrence still being counted has
nonzero tagged residual. Conditional on all choices already made,
a fresh coordinate keeps each such occurrence with probability at
most $6/p_j\le 2^{-b_j}$. Linearity of expectation gives a trial
with $\Psi_j\le A_j$. No independence between occurrences is used.

Enumerate every prime and multiplier for the new coordinate. Discard
a trial as soon as its current map reports more than $A_j V_j$
moving occurrences. When $V_j=0$ there are none. An aborted trial
cannot be needed to meet the bound. For a completed trial compute
the dense passing counts $D_j(c)$ with the current map and subtract
the reported moving counts $m_j(c)$ at \emph{every} cell, including
closed cells. This gives
\[
 C(c)=\frac{D_j(c)-m_j(c)}{\kappa_j(c)}.
\]
The division is exact in the integers. The result counts passing
genuine cuts without multiplicities and is independent of the
choice of map for this trial filter.

For each $i>j$ use the dense calculation with map $i$ and the same
first $j$ filter coordinates. Its count $D_i(c)$ gives the exact
numerator
\[
 M_i=\sum_{c}\bigl(D_i(c)-\kappa_i(c)C(c)\bigr).
\]
In particular the current map's kernel cannot be used in place of
the future kernel. These dense computations can be performed one
at a time. The address lengths are nondecreasing, so their outer
orbit counts are controlled by the corresponding map bounds at
lengths at least $\tau_j$.

Finally, $\sum_{c\in\mathcal O}C(c)$ exceeds $F_*$ by exactly
the number of zero-residual genuine cuts in $\mathcal O$. This
quantity is constant over the trials because every zero passes.
Choose a completed trial minimizing the computable objective with
$\sum_{c\in\mathcal O}C(c)$ in place of $F_*$. It minimizes the
true objective among the completed trials and therefore attains
the claimed bound. Keep the winning coordinate and proceed.
\end{proof}

All objective comparisons can be made by integer cross multiplication.
For $\mathcal K=1$ the same prescription gives one coordinate.
In general $\mathcal K\le 2^n$, so $J_*=O(\sqrt{n+1})$ and
$\max_j b_j=O(\sqrt{n+1})$. The prime and multiplier trials,
the number of carry offsets and the extra width of the group algebra
over $2^{e_j}$ each cost at most $2^{O(\sqrt{n+1})}$ times a
polynomial in $n+\beta+2$. The cap on current reports is useful
because, whenever $\tau_j>0$,
\[
 2^{\tau_j} A_j\le (J_*+1)2^{-s_*}.
\]
When $\tau_j=0$ every occurrence is stationary.

\subsection{Certification and recovery of the original output}

With the full winning filter, recompute the last map's corrected
counts $C(c)$ and the corrected sums $C_X(c),C_Y(c)$ of the
unmodified input values, again removing moving terms and dividing
by $\kappa_{J_*}(c)$. For each open cell test
\[
 C_X(c)+C_Y(c)-Z(T_c)C(c)=0 .
\]
The left side is the sum of nonnegative residuals over passing
genuine candidates. Consequently the test holds exactly when every
passing genuine candidate has residual zero, including the case of
an empty sum. Close the cells that pass. Since
$A_{J_*}\le 1/(2\mathcal K)$, at most $|\mathcal O|/2$ positive
residual occurrences survive in the open cells. Each cell that
remains open contains at least one. Thus each nonempty round closes
at least half of its starting cells. There are at most exponentially
many cells in a task with a fixed finite split family per block, so
$O(n+1)$ rounds suffice.

\begin{lemma}[Tagged replay]
The newly closed cells in each round can be used to recover the
attainable bit sums for each original output index, for any
permutation of the roles. One can perform the replay by a constant
number of forward or transposed evaluations of the same batch maps
and by streaming the corresponding moving corrections.
\end{lemma}
\begin{proof}
Freeze the maps, filter and set of newly closed cells before replay.
Use the coefficient ring $\mathcal R=\mathbb Z[z]/(z^3)$ and
formal variables $w_S$ to distinguish the original output indices.
For role $i$ and class $C$ attach the factor
\[
 q_i(C)=
 \begin{cases}
 z^{b_i(C)}, & i\in\{1,2\},\\
 w_{\Omega\setminus C}, & i=3.
 \end{cases}
\]
This factor is separate from the sign of the numerical summand.
In the dense calculation multiply the first and second input
monomials by $q_{\sigma(1)}(L_\alpha)$ and
$q_{\sigma(2)}(R)$ respectively. At a newly closed recipient
multiply the extracted count by
$q_{\sigma(3)}(\Omega\setminus T_c)$ and sum. Give all other
recipients weight zero. Subtract the same product of three factors
at every reported moving match in the selected cells, always using
the actual donor on the first input.

For this replay leave the positive stationary multiplicities in
place. If $\mathcal C$ denotes the set of newly closed cells, the
result is precisely
\[
 \sum_{c\in\mathcal C}\kappa_{J_*}(c)
 \sum_{\substack{U\sqcup V=s\\
 X(I\cup U)+Y(J\cup V)=Z(T_c)}}
 w_S z^{\epsilon_A+\eta_B},
\]
where $A,B,S$ are recovered by the inverse role permutation.
Indeed every true equality passes, every surviving genuine candidate
in a newly closed cell is a true equality, and all moving
contributions cancel. The largest possible degree is two.

No array with a separate formal polynomial in all the $w_S$ at each
entry is needed. If role 3 is last, the cell index determines $S$
and the extracted values are accumulated directly. Otherwise the sum
is linear in the operand that carries the $w_S$. Hold the other
operand fixed and apply the transpose of the linear computation to
the recipient weights. More explicitly, on the group coordinates use
the $\mathcal R$-bilinear pairing $\sum_h u_h v_h$. The transpose
of convolution by a fixed vector $v$ is convolution by the vector
with coordinates $v_{-h}$. This follows by changing the summation
index in the pairing. The transpose of selecting offsets adds the
recipient weights at those offsets. A gather transposes to a scatter
with addition, so repeated row reads and repeated input appearances
keep their full multiplicities. Transpose the subset transforms
by reversing their elementary additions or subtractions, and
transpose the factor matrices in reverse order. The powers of $z$
remain coefficients throughout.

Each batch contributes a linear functional that can be transposed
separately. Compute the fixed operand's transformed values for that
batch, apply the transposed output maps, the coordinatewise reversed
convolutions and the transposed input maps, and accumulate directly
at the original indices. The sparse input gather can be regenerated
by the same index loops. This uses a constant number of batch arrays
in addition to the cell data, factor tables and output accumulators.
The correction terms have explicit indices and can be subtracted
directly from those accumulators. No filter choices or closure tests
are transposed.
\end{proof}

Summing over all rounds, tasks and size profiles preserves the
presence of each genuine witness. Duplicate coverage contributes
positive integer multiples. For each $S$ take the smallest degree
with positive final coefficient of $w_S$. At least one degree is
present, since a minimizing old pair exists and is covered. The
bit refinement lemma now gives the next table. This proves the
reduction for any covering families and fixed linear maps satisfying
the stated interface. Bounds on their construction, the tensor
products and the cost of all probes are separate requirements for
the running time.
\section{Building the family of tasks}\label{sec:cover}
For a nonnegative vector $v$ write $|v|=\sum v_i$ and
$\cE(v)=\sum_{v_i>0}v_i\log(|v|/v_i)$ with binary logarithms.
Rates are log counts divided by $n$, except local rates, which are
divided by $N$. For a fixed number of classes the log of a multinomial
equals the entropy of its count vector up to $O(\log(n+2))$. Indeed,
under its own frequencies the type is modal, with probability between
one and the reciprocal of the number of types.

Write $\vP=(p_1,p_2,p_3)$ for the reordered frequencies. Use vectors
$\vG=(A,B,C)$ for the outer prefix, $\vY=(x,y,z)$ for the ordinary
suffix, and $\vZ=(a,b',c)$ and $\vX=(u,v,0)$ for the local prefix
and suffix. The prime distinguishes $b'$ from the number of blocks.
The design equation is
\[
 \vP=\vG+\vY+\lambda(\vZ+\vX).
\]
The numerical section gives $\vY,\lambda$ as functions of $\vP$.
We fix
\begin{align*}
 N&=10^{15}, &
 \vZ&=(.09778338,.13284396,.18878667),\\
 \vX&=(.08595350,.05830695,0),&
 (r,W,\Phi)&=(.13428149,.07543833,.85348054).
\end{align*}
All decimals are exact. The local counts $N\vZ,N\vX$,
address length $Nr$, row index length $NW$ and budget exponent
$N\Phi$ are integers. There are $b=\lfloor\lambda n/N\rfloor$
blocks of size $N|\vZ+\vX|$. Round the ordinary suffix counts
down and assign the remaining counts to the outer prefix.
These changes cost $O_N(\log(n+2))$ in global log counts, including
at zero frequencies. In the exterior region $\lambda=0$.

\subsection{A cover of one block}
Set $q=\cE(\vZ+\vX)-\cE(\vZ)-\cE(\vX)$.
Let $I_1,J_1,K_1$ denote the multinomial counts of a whole block,
its prefix and its suffix in this section. A uniformly chosen split
covers the fraction $J_1K_1/I_1$ of the colourings by symmetry.
Greedily choosing the split covering the most uncovered colourings
therefore needs at most
$\lceil (1+\ln I_1) I_1/(J_1 K_1)\rceil$ splits. Fix the resulting
family, breaking ties in lexicographic order. Its log size is at
most $Nq+10\log(N+1)$ by the type bounds. Its construction is
a finite constant, however large. The split family for $b$ blocks
is a Cartesian product. Each block uses the same linear map in
the relative numbering of its prefix.

\subsection{A cover of a global type}
First prescribe just the colour totals in the outer prefix, ordinary
suffix and union of all local blocks. The required rate is
\[
 Q=\cE(\vP)-\cE(\vG)-\cE(\vY)-\lambda\cE(\vZ+\vX).
\]
Here is a direct deterministic construction related to the covering
step in~\cite[Lemma 3.1]{row}. Divide $[n]$ into consecutive chunks
of size $\lceil\sqrt n\rceil$ except possibly the last. Enumerate
the $2^{O(\sqrt n\log(n+2))}$ possible arrays of colour counts $c_{ji}$
in the chunks with the given totals $n_i$. If the prescribed totals
for part $d$ and colour $i$ are $n_{id}$, assign $c_{ji}n_{id}/n_i$
to the corresponding chunk and part. Omit empty colours. For each
colour round this matrix to integers preserving row and column sums
and using only floors and ceilings. After subtracting floors this is
a bipartite flow problem with unit capacities on fractional entries.
The original fractions give a feasible flow, so an integral flow exists.

In each chunk greedily cover its colourings by assignments to parts
meeting those counts. Enumerate both finite sets directly. The
log number of assignments chosen in chunk $j$ is bounded by the
entropy of its colours minus the sum of within-part colour entropies,
plus $O(\log(n+2))$, by the same counting argument as for one
block. Equivalently the difference is the entropy of part counts
minus the sum of within-colour part entropies. Before rounding, the
first terms sum to at most the entropy of the global part counts
by concavity and homogeneity. The subtracted terms sum exactly
to their global counterparts because the proportions conditional on
colour are fixed. Each rounding changes the estimate by at most
$O(\log(n+2))$ per chunk. Stream the product of chunk lists for
each count array. This takes $2^{nQ+o(n)}$ tasks or fewer, with
subexponential preparation.

It remains to order the mixed region so every block has the
specified totals. A uniform permutation succeeds on a given
colouring with probability $I_1^b/I_{\rm mix}$, where $I_{\rm mix}$
is the multinomial for all mixed positions. Greedy covering needs
at most a polynomial factor times $I_{\rm mix}/I_1^b$
permutations, with log at most
$3b\log(N+1)+O(\log(n+2))$. Choose each image successively by
maximizing conditional expected coverage. For an uncovered colouring,
multiply the numbers of compatible local colourings and divide
by the multinomial for the still unplaced colours. Count each
pattern once, independently of how many splits witness it. Scanning
all mixed colourings takes at most $3^{.57n}\operatorname{poly}_N(n+2)$
per permutation, below the input scan allowance. When $b=0$ use
the empty permutation. Each admissible block colouring has a
witnessing split. This proves coverage even at vanishing frequencies.

\section{The tensor and its integer factors}\label{sec:factor}
Use batches of $2^{bNW}$ rows, padding the last batch with zeros.
Number a row by a word of $b$ letters of $NW$ bits each. Equality
of row numbers separates over these letters. All other tests on
whole block subsets, addresses and splits separate as well. Thus
the operator at a fixed ordinary transform position is the $b$-th
power of a single zero-one tensor $\cT$. For $b=0$ it is scalar
multiplication. The log dimensions of $\cT$, divided by $N$, are
at most
\begin{align*}
 U&=W+r+\cE(a+u,b'+c+v),\\
 V&=\cE(b'+v,a+c+u),\\
 Z_*&=W+\cE(b',a+c)+a+c+q+10^{-9}.
\end{align*}
The last axis permits every subset outside $J_\ell$ in its prefix.
The input axes retain whole subsets, so neither has a factor for
the number of choices of split.

For a fixed tensor $T$ let $R_j=\Rk(T^{\otimes j})$ be the least
number of pure integral terms, and put
$\arank(T)=\inf_{j\ge1}R_j^{1/j}$. Submultiplicativity gives the
same value as a limit. Apply Yan and Gan~\cite[Theorem 1.1 and
Corollary 1.2]{yg} to the fixed format, specializing the universal
identity to integers. To use integer log dimensions, set
\[
 (\bar U,\bar V,\bar Z)=10^{-9}(723085349,520818327,849527591).
\]
These are coordinatewise upper bounds on $(U,V,Z_*)$. Pad each
axis with zeros to the corresponding dimension
$2^{N\bar U},2^{N\bar V},2^{N\bar Z}$. The log dimensions form
an acute triangle. The three-group bound gives
\begin{equation}\label{eq:rank}
 \frac{\log\arank(\cT)}{N}
 \ \le\ \frac{2\bar U\bar V\bar Z}
 {\sqrt{((\bar Z+\bar U)^2-\bar V^2)(\bar V^2-(\bar Z-\bar U)^2)}}\ <\ \Phi .
\end{equation}
We check the strict inequality below. Restricting the padded
identity to the original coordinates preserves the upper bound.
\subsection{Computing factors without knowing the threshold}
The strict inequality implies that some positive power $k$ has
rank at most $2^{kN\Phi}$. Tensoring a decomposition at that power
and using direct products for the remainder gives the right
exponential budget. It does not tell us the value of $k$. The
following procedure avoids including $k$ or its factors in the program.

\begin{proposition}\label{prop:generator}
For every fixed nonzero integer tensor $T$ there is a deterministic
algorithm producing a factored plan for $T^{\otimes m}$ with $L_m$
terms such that $L_m^{1/m}\to\arank(T)$. Its setup and access to
one specified coefficient cost polynomial time in $m+1$ for fixed
$T$. The two input factors can be chosen binary.
\end{proposition}
\begin{proof}
Let the dimensions of $T$ be $a_*,b_*,c_*$. Construct a plan for
a group of $s$ copies. For each $1\le k\le s$ put $t=\lfloor s/k\rfloor$,
$e=s-kt$, $D=T^{\otimes k}$ and $(A',B',C')=(a_*^k,b_*^k,c_*^k)$.
Try each $1\le r'\le\min(t,A'B')$. For each partition $\pi$ of
$[t]$ into at most $r'$ classes let $h_\pi(x)$ record the histogram
of letters of $x\in[A']^t$ on each class. Make a matrix $E$ with
rows $(x,y)$ and columns $(\pi,\alpha,\delta)$, using all occurring
histogram pairs. Its entries are
\[
 E_{(x,y),(\pi,\alpha,\delta)}
 =[h_\pi(x)=\alpha]\,[h_\pi(y)=\delta].
\]
For every $z\in[C']^t$ solve over the integers
\[
 Ew_z=\left(\prod_{j=1}^t D_{x_j,y_j,z_j}\right)_{x,y}.
\]
Discard the choice if any system fails. Each surviving column is
one binary rectangle with output vector formed by its coordinates
in the $w_z$. Omit zero vectors. At $r'=t$ take just the
singleton partition, giving the direct input-pair expansion.
Use direct products for the remaining $e$ copies. Keep a shortest
plan among these choices with ties broken in enumeration order.
Call its length $H_s$. The choice $k=s$ always works.

Fix $k$ for the analysis and suppose $t>R_k$. With $r'=R_k$ take
any integral rank decomposition of $D$ of that length, solely to
prove solvability. In its $t$-fold expansion a word of term labels
induces the partition by equal labels. Its input vector is constant
on every histogram class of that partition, as the factors in a
class are identical functions applied to its letters. Both inputs
therefore expand integrally in the prescribed indicators. Summing
over words proves solvability simultaneously for all output words.
There are at most $R_k^t$ partitions, and each class needs at most
$A'+B'-2$ independent histogram entries. Hence
\[
 R_s\le H_s\le(a_*b_*)^e R_k^t (t+1)^{R_k(A'+B'-2)} .
\]
First let $s$ tend to infinity with $k$ fixed, then take the infimum
over $k$. This proves $H_s^{1/s}\to\arank(T)$.

Integer image membership here needs only polynomial bit time in
the explicit systems. Find a maximal nonsingular minor
$Q'=E_{I,J}$ by rational elimination, put $h=|\det Q'|$ and
$M=h(Q')^{-1}$. Handle the zero matrix directly. For target $v$,
test $E_{:,J}Mv_I=hv$ and solve
$ME_{I,:}w=Mv_I\bmod h$. Any solution lifts by adding
$(Mv_I-ME_{I,:}w)/h$ in positions $J$, since restriction to $I$
is injective on the column span. Conversely an integer solution
passes both tests. Reduce a congruence row to one pivot by pairwise
unimodular Bézout operations. Solve the pivot congruence by a gcd,
substitute the resulting residue plus a free multiple into the
remaining rows, then unwind in reverse order. Reduce all coefficients
modulo $h$ throughout. A zero pivot requires zero right side modulo
$h$. Minors have polynomial bit length by the determinant bound,
and the number of operations is polynomial in the system size.

For $m\ge1$ take $s=1+\lfloor\log m\rfloor$, $d'=\lfloor m/s\rfloor$
and use $d'$ groups plus a direct tail. There are at most $s^2$
trials, each with at most $(r')^t\le(a_*b_*)^s$ partitions,
generated by restricted growth words. Each has at most
$(a_*b_*)^s$ histogram pairs, generated by enumerating input pairs.
All systems have size $(a_*b_*c_*+1)^{O(s)}$ and input bit length
$O_T(s+1)$. Thus tables fit the claimed polynomial bound. Products
of group coefficients are accessed by mixed-radix indices. If $P_*$
counts nonzero input pairs of $T$, then
$L_m=H_s^{d'}P_*^{m-d's}$, proving the limit.
\end{proof}

For $\cT$, eventually $H_s\le2^{sN\Phi}$ by~\eqref{eq:rank}.
Each dimension is also below $2^{N\Phi}$. Apply the three factor
maps group by group, padding a group to the maximum of its dimensions
and its plan length. Each such local map has polynomial size in
$b+1$. The direct tail adds only a polynomial. The product of padded
lengths is therefore at most $2^{bN\Phi}\operatorname{poly}_{\cT}(b+1)$.
A fixed constant covers the finitely many exceptional $b$. The
same argument works for transposes. Polynomial coefficient bit
lengths remain polynomial after $O(b+1)$ groups. The identity is
integral, so all these maps act in the filter rings.
\section{Time and space accounting}\label{sec:cost}
We now bound the cost of the reduction. Throughout this section
an allowance of rate $a$ means at most
$2^{na+o(n)}\operatorname{poly}_N(n+\beta+2)$, with the sublinear
term uniform over the profiles. We account separately for the
small losses that are linear in $n$ at fixed $N$.

\subsection{Filter arithmetic}
For $j$ coordinates one ring operation costs rate $e_j/n$.
To see this, encode a group element as a mixed-radix exponent
with radices $2p_\nu$. Ordinary polynomial multiplication then
keeps the coordinate sums separate. Reduce each resulting digit
modulo $p_\nu$ and accumulate. The padded length is at most
$2^{e_j+O(\sqrt{n+1}+\log(n+2))}$. Constant-degree tags add a
constant number of products.

Here is an elementary way to attain the required cost on the stated
machine. Split length-$L$ polynomials into $h=n+2$ consecutive
blocks of equal padded length. Treat the block shift as a new
variable, evaluate at $0,\ldots,2h-2$, multiply the shorter
polynomials recursively, interpolate and recombine. Pad the initial
length to a power of $h$ and stop at length one. The work and
storage are at most
$L\,2^{O(1+\log L/\log h)}\operatorname{poly}(n+\beta+2)$,
by counting the $2h-1$ children per node and polynomial work per
coefficient there. Vandermonde inverses have a common denominator
and numerators of polynomial bit length by the determinant bound.
Divide exactly at every interpolation. Evaluations add at most
$O(h\log h)$ bits per level before products. Thus every integer
has polynomial bit length, including in the tensor maps, inversions,
moment sums and transpose. The high-water mark can be bounded by
reusing dense arrays across batches and retaining only active
dictionaries, index lists and accumulators. All indices use
polynomially many bits.

\subsection{Mask costs}
For a prefix vector $h=(i,j,l)$ put
\begin{align*}
 R(h)&=\cE(h), & B(h)&=\cE(j,i+l),\\
 D(h)&=B(h)+i+l, & M(h)&=2R(h)-D(h),\\
 L(h)&=\inf_{\xi,\zeta>0}
 \left\{|h|\log\frac{2+\xi+\zeta+\xi\zeta}{2}
             -i\log\xi-l\log\zeta\right\}.
\end{align*}
Write subscripts $0,1$ for evaluation at $\vG,\vZ$, respectively,
and $c_R=\log(5/2)$. The letter $B$ without an argument in
$\vG=(A,B,C)$ still denotes a frequency.

Consider a uniformly random mask in a prefix piece. For each
recipient, its donor is uniform among subsets outside the second
colour. The probability of correct size is a binomial coefficient
times $2^{-\#\text{positions outside the second colour}}$.
Multiplying by the number of recipients gives expected rate $M$.
For the left list, the choices of membership in $E,O$ have weight
polynomial $1+\xi+\zeta$ outside the mask and $1+\xi\zeta$
inside. Taking independent averages at each position gives the
polynomial in $L$. Bounding the required coefficient by evaluation
at any positive weights proves that estimate. For the right list
ignore the size restriction, with two choices outside the mask and
three inside. The expected rate is $|h|c_R$. These estimates concern
prefix records before multiplying by suffix counts.

For the local binary linear map, average over a uniform local
address as well. At any nonzero address a random map gives a uniform
mask. At address zero the first two counts are bounded by the
number of prefix colourings and the right count by $2^{N|\vZ|}$.
Choose one fixed map minimizing the sum of the three average counts
divided by their respective upper expectations, using the exact
combinatorial expectations. The minimum is at most three. The
resulting rates, up to $\log(6)/N$, are
\[
 m_1=\max(M_1,R_1-r),\qquad
 l_1=\max(L_1,R_1-r),\qquad r_1=|\vZ|c_R .
\]
All local searches can be exhausted once at fixed $N$.

For each required address length $\tau$, choose the global columns
in order. At a given step consider just the addresses with their
highest nonzero bit in the new column. Each image under a uniform
new column is uniform, whatever the previous columns. Its outer
mask and local addresses are independent, so the three expectations
factor across pieces. Use a fourth quantity, the fraction of
second-colour sets $J_0$ containing the outer mask. Its expectation
is $2^{-|P_0\setminus J_0|}$. Minimize the sum of the four counts
normalized by their expectations over the new addresses, ignoring
zero expectations. This bounds each by four times its expectation.
Sum over highest bits. The mean outer kernel size over $J_0$ is
at most $1+4(2^\tau-1)2^{-|P_0\setminus J_0|}\le5$.
This kernel need not equal the full stationary kernel in the
correction identity.

All these choices are deterministic. For a fixed mask count donors
as in Section~\ref{sec:filtered-reduction}, left pairs by the two
polynomials above, and right records by $2^{|P|-|D|}3^{|D|}$.
The fourth numerator uses a binomial coefficient. These integer
counts and their means can be computed by coefficient extraction
and products over pieces, with polynomial bit cost per tested
image for fixed $N$. Exhausting possible new columns and new
addresses costs at most
$2^{|P_0|+bNr+\tau}\operatorname{poly}_N(n+2)$.
Since $r<|\vZ|$, the first two terms in the exponent total at most
$n$. Columns and addresses can be streamed.

\subsection{Central profiles}
Write
\begin{align*}
 m&=|\vG|+\lambda|\vZ|,& d&=|\vY|,& k&=x+y+\lambda|\vX|,\\
 K&=\cE(x,y)+\lambda\cE(\vX),&
 S&=\cE(x+y,z),& H&=S+K .
\end{align*}
Thus $\log\mathcal K\le nK+O_N(\log(n+2))$, the number of
suffix unions has rate $S$ and the number of disjoint suffix pairs
has rate $H$. Choose the central offset of Section~\ref{sec:filtered-reduction}
with $0\le t\le \min(A+C,K)$. Up to the local losses specified
below, the time rate is $Q$ plus the maximum of
\begin{align}
 & B_0+\lambda\Phi+d+K+\max(0,A+C-t-\lambda W),\label{eq:dense}\\
 & D_0+1-|\vG|,\label{eq:gather}\\
 & \lambda q+\max\left\{\begin{aligned}
 &M_0+\lambda m_1+S+t,\\
 &L_0+\lambda l_1+H+t,\\
 &m c_R+\cE(y,x+z)+\lambda\cE(v,u)+t,\\
 &R_0+\lambda R_1+S,\quad 1+K,\quad m+S+2k
 \end{aligned}\right\}.\label{eq:correction}
\end{align}
Peak space has rate at most
\begin{equation}\label{eq:space}
 \max\{1,\ R_0+\lambda(R_1+q)+S,\ \lambda\Phi+d+K,\
         m\log 3,\ 1+K\}.
\end{equation}

To verify~\eqref{eq:dense}, at stage $j$ also allow any later map
$i\ge j$. For each $J_0$ the exact number of rows is
$2^{|P_0\setminus J_0|-\tau_i}\kappa_{0,i}(J_0)$, with $\kappa_{0,i}$
the outer kernel size. Sum the ceiling of this count divided by
$2^{bNW}$ over $J_0$. The mean kernel bound gives rate
$B_0+\max(0,A+C-\tau_i/n-\lambda W)$.
Each batch has rate $\lambda\Phi+d+e_j/n$ by
Section~\ref{sec:factor}, including the ordinary transforms.
We have $e_j\le nK+O_N(\log(n+2))$ and
$e_j-\tau_i\le e_j-\tau_j\le n(K-t)+O_N(\log(n+2))$
by the offset rule, also when the length is capped. This proves
the first line.

For~\eqref{eq:gather}, visit only actual representatives and all
addresses once each. An address selects its local address without
a second loop. For each visit there are at most $2^{n-|P_0|}$
choices of the ordinary and block subsets. Sparse monomial entries
are added before the zeta transform. The row formula cancels the
address factor and leaves the mean kernel bound. Generating the
second input once per batch fits the dense allowance. For readout
test canonical preimages by elimination, skipping invalid outer
prefix sizes before visiting local cells. This enumerates each
actual cell once. Extract only the $2^j$ selected offsets at that
cell. The reverse gather and scatter obey the same bounds.

For~\eqref{eq:correction}, address zero has no moving occurrences.
For the current map the number of possible moving matches has rate
at most $M_0+\lambda m_1+S+\log(\mathcal K)/n+\tau_j/n$
per split. The abort rule removes all but a fraction $A_j$ plus
one match. Since $2^{\tau_j} A_j\le (J_*+1)2^{-s_*}$ when
$\tau_j>0$, this gives the first term. When $\tau_j=0$ skip both
lists. The next two terms charge the two lists before matching,
using $\tau_j\le nt+O(1)$. Only the right suffix set is needed
on the right. The fourth term counts cells. For structural keys
enumerate $K_1\subseteq D,K_2\subseteq P\setminus D,V\subseteq Q$
and test feasibility on both sides before generating records.
There are at most $2^n$ keys per address. This gives $1+K$,
which also pays for column selection. The last scan allowance
$m+S+2k$ suffices even for visiting all pairs of subsets of a
specified suffix union for each binary prefix mask. It may be
retained as a conservative bound.

One dictionary for a structural key holds at most $2^{|P|}$
right records. The left list is streamed, matches are accumulated
at once and all dense trials reuse their arrays. Together with
the cells, the input and output arrays and one batch, this proves
\eqref{eq:space}. The number of role profiles, bit steps and rounds
is polynomial. Trials, offsets, chunk covers and filter arithmetic
contribute $2^{o(n)}$ times polynomial factors.

\subsection{Exterior profiles}
Here $b=0$, $m=|\vG|$, $d=1-m$, $k=x+y$. Put
\[
 D'=D_0+d,\qquad
 F'=\max\{m c_R+d+K,\ L_0+H+K,\ M_0+H\}.
\]
In this formula we may replace $L_0$ by the explicit fixed-weight
upper bound used in Section~\ref{sec:numeric}. Take
$s_*=n\max(0,(F'-D')/2)+O(1)$ rounded to a nonnegative integer.
Approximating each log to additive $O(1/(n+2))$ suffices. Process
one row at a time. The time rate is bounded by
\begin{equation}\label{eq:outer}
 Q+\max\{m\log 3+d,\ 1+k,\ m+S+2k,\ (D'+F')/2\}.
\end{equation}
Indeed before capping, the dense rate is at most $D'+s_*/n$
up to rounding. After capping it is at most $B_0+d+K\le1+k$.
For positive address length, list construction and moving reports
cost at most $F'-s_*/n$ up to rounding, by the same abort inequality.
At length zero no corrections are needed. If $F'<D'$, use
$D'\le m\log 3+d$, which follows by maximizing binary entropy
plus the first and third mass. Filling and cell visits fit the
same bound. The exterior space rate is at most
$\max\{R_0+S,d+k,1+k\}$ by the direct dictionary bound.
\section{Numerical certificate}\label{sec:numeric}
Let $U_0=(1,1,1)/3$, $E=(0,1/2,1/2)$, $F=(0,1,0)$ and set
\[
 e=U_0+(-.044,.022,.022),\qquad f=U_0+(-.022,.044,-.022).
\]
The sorted profiles form the triangle $U_0 E F$. Use affine
interpolation on $U_0ef$ with the following data.
\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Point & $x$ & $y$ & $z$ & $t$ & $\lambda$\\
\midrule
$U_0$ & .03806275 & .02856978 & .05246780 & .12817424 & 1\\
$e$   & .02529158 & .04331520 & .06974475 & .12156583 & .95558245\\
$f$   & .04359808 & .04558491 & .05562060 & .13049283 & .87720670\\
\bottomrule
\end{tabular}
\end{center}
On $eEF$ and $eFf$ take $\lambda=0$ and interpolate from the next
table. On the shared central boundary either construction suffices.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Point & $x$ & $y$ & $z$\\
\midrule
$e$ & .10171214 & .09330178 & .16518759\\
$f$ & .10571655 & .09450537 & .14369868\\
$E$ & 0 & .16042557 & .23984619\\
$F$ & 0 & .26511467 & 0\\
\bottomrule
\end{tabular}
\end{center}
All piece counts are nonnegative at the vertices and hence throughout.
The central constraints on $t$ follow at the vertices and extend by
concavity of $K$ and affinity of $A+C$.

\subsection{From a continuum to finitely many tests}
For positive $w$ use the global upper bound
$\cE(v)\le\sum_i v_i\log(|w|/w_i)$. In the central case absorb
$\lambda q$ into the cover rate, subtracting it from the first two
lines~\eqref{eq:dense} and~\eqref{eq:gather}. For the four frequency
vectors $v_j=\vG,\vY,\lambda\vX,\lambda\vZ$ we have
\[
 Q+\lambda q=\cE\big((|v_j|)_j\big)
              -\sum_i\cE\big(((v_j)_i)_j\big).
\]
The same identity holds for the two exterior pieces with $Q$ on
the left. Replace just the positive entropy on the right by a
tangent. The resulting function is convex. For other positive
entropies use tangents as well, using
$M(i,j,l)=\cE(j,i+l)+2\cE(i,l)-i-l$ and $H=\cE(\vY)+\lambda\cE(\vX)$.
In the exterior term $(D'+M_0+H)/2$ first cancel to obtain
$R_0+(d+H)/2$. All local rates use their fixed proportions and
scale linearly. In $L$ use fixed positive weights at each anchor
$(i,j,l)$ obtained from
\[
 a_0=2i+j+2l,\quad h_0=(a_0-\sqrt{a_0^2-8il})/2,\quad
 (\xi,\zeta)=\frac{2}{j+h_0}(i-h_0,l-h_0).
\]
Round the square root down to a multiple of $10^{-18}$ before
forming these weights. Only positivity is needed. The resulting
upper bounds are maxima of convex functions, so vertex tests suffice.

Subdivide $U_0ef$ into four triangles by edge midpoints, four
times. Anchor each small triangle at its centroid except the one
with vertex $U_0$, anchored at $U_0$. In the exterior use the common
anchor $(e+f)/2$ with $\vY=(.10356563,.09402118,.15447237)$.
Use the proportions $(13,7)$ for the tangent of $S$ in the exterior
scan $m+S+2k$. The certificate evaluates $768$ central and four
exterior vertices, counting repetitions. Here are upper bounds
before the local losses.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Region & Time rate & Space rate\\
\midrule
Central  & 1.484513811 & 1.371616625\\
Exterior & 1.483739024 & 1.362223504\\
\bottomrule
\end{tabular}
\end{center}

For reproducibility, evaluate logs by scaling into $[1,2]$ with
powers of two. For $z=(x-1)/(x+1)$ approximate $\ln x/2$ by
$\sum_{j=0}^{23}z^{2j+1}/(2j+1)$. The tail is at most
$3^{-49}/(49(1-1/9))$. The checker floors $z$ and successive
power products and quotients at scale $10^{26}$. Each power error
is below $10^{-24}$ by induction using $z\le1/3$. Divide by the
same approximation at $x=2$ and floor at scale $10^{17}$.
Each log error is below $10^{-15}$. The displayed rate tests use
a $10^{-11}$ margin, exceeding the sum of these errors even with
the repeated entropy terms (each tangent has total mass at most
one and each expression uses fewer than 100 signed log contributions
counted with multiplicities).

The computed upper bounds $(U,V,Z_*)$ differ by less than
$10^{-12}$ per coordinate from
\[
 (.723085348761,\ .520818326210,\ .849527590536).
\]
Each fits the corresponding padded width with a margin exceeding
$10^{-11}$. Let $(u_*,v_*,w_*,p_*)=N(\bar U,\bar V,\bar Z,\Phi)$.
The final disk test uses integers only. Check
$0<v_*<u_*<w_*<u_*+v_*$, $w_*^2<u_*^2+v_*^2$ and
\[
 (2u_*v_*w_*)^2<
 p_*^2\big((w_*+u_*)^2-v_*^2\big)
       \big(v_*^2-(w_*-u_*)^2\big).
\]
Local split rounding, the permutation cover and the linear map
allowance together cost at most $30\log(N+1)/N<10^{-9}$ in rate.
Indeed the three contributions per block are at most
$10\log(N+1)$, $3\log(N+1)$ and $\log 6$ bits, respectively.
The output width already includes a separate $10^{-9}$ allowance.

\subsection{Consequence for the proposed bound}
In particular the time and space rates including these losses are
strictly below $1.484514$ and $1.371800$. Absorb polynomial
overheads in a common power of $n+\beta+2$. For the remaining
sublinear losses and integer rounding choose an integer $\ell\ge0$
at each size with $3000000\ell\le n+K_0$ for a fixed $K_0$.
Such a constant exists because all the sublinear terms above
are uniform, and the finitely many exceptional sizes can be
absorbed by increasing $K_0$. The resulting bounds have binary
exponents $\lfloor1.484514n\rfloor+\ell$ and
$\lfloor1.371800n\rfloor+\ell$. The exact comparisons
\[
 2^{2828}100000^{1905}\le279823^{1905},\qquad
 2^{487}1000^{355}\le2588^{355}
\]
give Claim~\ref{cl:goal} with an extra constant $2^{K_0}$.
All choices use finite loops or the specified arithmetic procedures.
The guarantee for their cost depends on the asymptotic identity
in~\cite{yg}. In particular the analysis supplies neither a useful
value of $K_0$ nor an input size where the method beats enumeration.

\section{Code and formal verification}\label{sec:verification}
The accompanying draft uses Lean 4.37.1 and its standard library.
The command \texttt{make replay} builds the project and prints
the statements and axiom dependencies. The command \texttt{make check}
runs separate Python checks. The central certificate above is the
first profile of \texttt{scripts/check\_mixed.py}.
The file \texttt{scripts/power\_decomposition.py} implements the
integer factor generator for finite experiments.

\paragraph{Statement.}
\texttt{MSSC.MainClaim} is a proposition. It quantifies a finite list
of instructions and two constants before the input size, weight
width and two tables. The state stores signed integers at natural
addresses. Instructions perform direct arithmetic, indirect loads
and stores, conditional jumps and halting. Lengths of the input
and output arrays are $2^n$. Masks represent subsets, so $a$ is
valid for $s$ if its bitwise intersection with $s$ is $a$, and
the complementary mask is $s-a$. The claimed output must attain
the minimum and be a lower bound on every valid cut.

\subsection{A verified algorithm on lists of occurrences}
We first separate correctness of the filter from the problem of
evaluating it within the claimed time. A cover in Lean is a list of
lists of ordered pairs $(S,A)$, with $A\subseteq S$. Every legal
pair must occur at least once. The same pair can occur in several
cells. A cell may mix several output indices. On genuine occurrences
let $r$ be the prefix residual, in a form $X+Y-Z$. The list algorithm
can inspect the occurrences directly.

\begin{proposition}[Deterministic closure on a given cover]\label{prop:greedy}
At the start of a round let $C$ be the number of open cells and $K$
the largest number of occurrences in one of them, using zero for an
empty maximum. Put
\[
 j=1+\left\lfloor\sqrt{\lfloor\log(2K)\rfloor}\right\rfloor
\]
with integer log zero at argument zero. Use $j$ coordinates with
$p=8\cdot 2^j$, choosing each by minimizing the number of passing
occurrences among the current survivors. With the computed prime
lists below, at most $\lfloor C/2\rfloor$ cells stay open. If $C_0$
is the initial number of cells, $1+\lfloor\log C_0\rfloor$ rounds
suffice. This algorithm gives the exact signed convolution for
every legal complete cover.
\end{proposition}
\begin{proof}
Use $B=1+\max_i\lfloor\log|r_i|\rfloor$ on the current list, with
the same convention at zero. Take the first $Bp$ primes at least
$p$. The Lean proof of \texttt{MSSC.Filter.primeSupply} puts them
below or at $64(Bp)^2$ by comparing upper and lower bounds on a
common multiple of consecutive integers. The implementation stops
as soon as the list is complete. It has the same result as taking
the required prefix after exhaustively testing the interval.
There are at most $64(Bp)^3$ pairs of prime and multiplier.

The normalized experiment chooses a prime uniformly, then a
multiplier uniformly for that prime. Theorem
\texttt{MSSC.Filter.generatedPrimeBound} proves the $6/p$ estimate
with integer denominators. In particular for nonzero $r=X+Y-Z$ and
a modulus coprime to $r$ the number of passing multipliers is at
most $(4q+p)/p$. The proof also bounds the exceptional moduli.
The scan compares scores once per pair, even though the pairs
can have different probabilities. The minimum never exceeds
the weighted mean. The common multiple of all moduli used to
prove this statement is absent from the scan.

Every equality contributes one to the observed score for every
choice. Removing this unknown common offset does not change a
minimizer. Hence the number of surviving nonzero residuals decreases
by a factor of at least $2^j$ per coordinate. Initially there are
at most $KC$ of them. Since $2^{j^2}>2K$, after the final coordinate
at most $\lfloor C/2\rfloor$ nonzero residuals remain. Each failed
moment test requires at least one such occurrence. Retry failed
cells with their original lists. Iterating the bound on the number
of open cells proves termination.

All residuals in the first round of a bit step are nonnegative
when the previous prefix minima are correct. In a closed cell the
zero sum forces every surviving residual to vanish. Projecting
to an original output index preserves this fact, even when the cell
contains other outputs. Every genuine winner survives all filters
and appears in some closed cell. The two flags therefore report
the attainable bit sums zero and one. The refinement lemma and
induction on the prefix length give the desired output, starting
from the zero table.
\end{proof}

Theorems \texttt{MSSC.Greedy.round\_half},
\texttt{MSSC.Greedy.complete} and \texttt{MSSC.Greedy.convolution}
check Proposition~\ref{prop:greedy}. The definition
\texttt{MSSC.Greedy.reportOnly} uses only closed cells.
The more general \texttt{MSSC.Mixed.report} permits arbitrary
equality-preserving probes and a final exact scan of unresolved
cells. The proof identifies these two procedures for the greedy
schedule because the remaining list is empty.
The executable \texttt{MSSC.Greedy.compute} uses an exhaustive
cover. Its equality to the independent minimum computation is
\texttt{MSSC.Greedy.compute\_correct}.

The list implementation explicitly visits the occurrences. It
does not attain the proposed time bound. The fast construction
must also control moving occurrences at current and future masks.
The weighted estimate in \texttt{MSSC.Select.pick\_spec} allows
arbitrary natural weights after clearing denominators.
Theorem \texttt{MSSC.Select.bounded\_minimizer} allows a constant
offset and rejecting trials already known to violate the cap.
Computing those objectives with the proposed shared products
within the required cost is a separate obligation.

\subsection{Algebraic components}
The lemma \texttt{MSSC.Mask.mixed\_row\_recovered} proves
row translation and kernel correction for a supplied score.
For a supplied length-$k$ factor list of size $a\le B^k$ and
lists of lengths $d_i$ for the shorter remainders, the theorem
\texttt{MSSC.Tensor.allPowersWithCap} constructs an exact list
for every power $m$. Its length is
\[
 a^{\lfloor m/k\rfloor}d_{m\bmod k}\le
 \big(\max_{0\le i<k}d_i\big) B^m .
\]
The theorem \texttt{MSSC.Profile.diskChecked} proves the padded
integer disk test. The theorem \texttt{MSSC.Profile.uniformBlock}
uses this test and a direct one-copy plan to obtain a single
block valid at all powers, conditional on
\texttt{MSSC.Profile.RankInput}. This hypothesis requires eventual
integer decompositions at every strictly admissible integral
exponent for the padded format. Theorem
\texttt{MSSC.Tensor.apply\_profile} proves equality with dense
bilinear contraction on integer input lists and bounds the number
of transformed products under the same hypothesis. The paired
identity \texttt{MSSC.Tensor.weighted\_correct} verifies transposition.
These results do not charge for applying all the linear maps or
give a proof of the external rank theorem.

\subsection{RAM program and outstanding proof}
The theorem \texttt{MSSC.RAM.direct\_iff\_backend} shows that the
logical certificates can be removed from the machine statement
while keeping the same cost caps. More precisely, for bounded input tables an
output admits the certificates if and only if it is their convolution.
One direction uses signed refinement. For the other, construct
certificates using an exhaustive cover, then use uniqueness of
the minimum. This is an existence argument for logical witnesses.
The RAM need not store them.

For a concrete link to code, prepare three consecutive integers
per output index $i$ starting at address $64+3\cdot2^n+3i$.
They are the prefix minimum just before the final bit step and the
two flags for that step. Place the shift, destination and source
pointers, one and the loop counter in registers 55 through 59.
Registers 50 through 59 never intersect the output interval
$[2+2\cdot2^n,2+3\cdot2^n)$. For $n\le4$ the interval ends at
most at 50, and for $n\ge5$ it starts at least at 66.
The original inputs may be overwritten after their last use.

\begin{proposition}[Output program]\label{prop:output}
On a state satisfying \texttt{MSSC.RAM.OutputReady}, the fixed
19-instruction suffix first halts after $18\cdot 2^n+1$ steps.
It writes the decoded values and preserves the record tape,
address high-water mark and width. For initial width $w$ its
additional time charge is exactly $(18\cdot2^n+1)w^2$.
\end{proposition}
\begin{proof}
One iteration uses six instructions for the three reads and source
increments, seven for the refinement, two for signed conversion
and the store, two for advancing the destination and counter and
one conditional jump. With $k$ outputs written the next source and
destination point to record and output $k$ respectively, and the
counter equals $k+1-2^n$. The jump after the increment is taken
exactly while another output remains. The final stop costs one
instruction. The width and address assumptions cover each
intermediate value and access. The two Lean proofs are
\texttt{MSSC.RAM.outputLoop\_correct} and
\texttt{MSSC.RAM.outputLoop\_live\_before}.
\end{proof}

Theorem \texttt{MSSC.RAM.filtered\_output} instantiates this loop
on a state constructed from the verified list algorithm. The state
constructor runs in Lean, outside the measured suffix. Charging
its work from the actual input state is essential for the full bound.

The remaining sufficient statement \texttt{MSSC.RAM.Producer}
asks for one finite program prefix, chosen before the input, that
prepares the three values and control registers from the original
tables. It must reach the suffix entry with polynomial word width.
Writing $P=n+\beta+2$, the phase conditions require at most
$P^r2^{v(n)}$ phases and per-phase bounds
\begin{align*}
 \text{instructions}&\le P^d2^{\lfloor1.484513816n\rfloor+e(n)},\\
 \text{cells including retained data}&\le P^d2^{\lfloor1.371616630n\rfloor+e(n)}
\end{align*}
for fixed degrees and nonnegative integer functions $e,v=o(n)$.
The two allowances for local count losses are included in the
rates. Counts sum over the phases for time and take a maximum for
space. The file \texttt{Schedule.lean} proves the required closure
rules for sublinear overheads, including fixed multiples of
$(\lfloor\sqrt n\rfloor+1)(\lfloor\log n\rfloor+1)$ and
$\lfloor n/\lfloor\log(n+2)\rfloor\rfloor+1$.

Lean checks the implications
\[
 \texttt{MSSC.RAM.Producer}\ \Longrightarrow\
 \texttt{MSSC.MixedBackend}\ \Longrightarrow\ \texttt{MSSC.MainClaim}.
\]
The first, \texttt{MSSC.RAM.backend\_of\_producer}, appends the
output program, pays for its iterations and converts instruction
and cell counts to bit costs. The second,
\texttt{MSSC.main\_of\_backend}, applies signed correctness and
the integer inequalities in \texttt{MSSC.absorb}.

\paragraph{Open proof obligations.}
No proof of the first premise has been supplied. In particular,
one needs the efficient mixed cover and choice of maps, the
integrated evaluation and correction of filtered products, the
rank bound and the numerical phase estimates, all linked to a
program starting at the actual inputs. Claim~\ref{cl:goal} remains
open in Lean.

The partial Lean formalization and numerical checks are available at\\
\href{https://github.com/nikat/ai-math-results/tree/ee223cf9783e9043825caed1903a233b373e904f/results/min-sum-subset-convolution}{\texttt{ee223cf9783e9043825caed1903a233b373e904f}}.

\paragraph{Reproducibility.}
For a small signed example, take the two input tables in increasing
mask order to be $(2,-4,3,1)$ and $(-1,5,-6,7)$. The output table
is $(1,-5,-4,-10)$. In particular the last entry is the minimum of
$9,-10,8,0$. The Lean reference module checks all four entries at
build time. A separate test uses the adaptive filter with generated primes
on the tables $(0,-1)$ and $(0,1)$ and checks both answers
$(0,-1)$. These exercises do not use a large tensor power.

\paragraph{Contributions.}
OpenAI ChatGPT and Codex did most of the research work, including
the construction, the partial Lean formalization and the manuscript,
under the direction of Nikita Miropolskiy.

\end{document}